\documentclass[12pt,a4paper]{amsart}
\usepackage[OT1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[paper=a4paper,textwidth=6.1in,textheight=9in,centering,headsep=16pt]{geometry}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage{hyperref}
\definecolor{inkblue}{RGB}{17,62,107}
\hypersetup{
  colorlinks=true,allcolors=inkblue,bookmarksnumbered=true,
  pdftitle={Representing positive rationals by three shifted primes},
  pdfauthor={Yuchen Fan},
  pdfsubject={Multiplicative representations by shifted primes},
  pdfkeywords={Elliott, shifted primes, rational numbers, sieve methods}
}
\makeatletter
\@ifundefined{subjclassname@2020}
  {\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}}{}
\makeatother
\newtheorem{theorem}{Theorem}
\theoremstyle{plain}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}

\numberwithin{equation}{section}
\allowdisplaybreaks[4]

\title[Three shifted primes]{Representing positive rationals by three shifted primes}
\author[Yuchen Fan]{Yuchen Fan}
\address{Courant Institute of Mathematical Sciences, New York University,
New York, USA}
\email{yf2085@cims.nyu.edu}
\date{}

\begin{document}

\begin{abstract}
For fixed coprime positive integers $a,b$, we study representations
of $a/b$ in the form $(p+1)(q+1)/(r+1)$ with $p,q,r$ prime.
We give a proposed proof that the number of ordered representations
with $X<r\leq 2X$ is $\gg_{a,b} X(\log X)^{-\frac{12}{5}}$.
This would give three factors, with prescribed signs, in Elliott's
second conjecture on shifted primes. The main step is an extension
of a multiplier estimate of Hughes in which a bounded coefficient
may depend on the entire product of the selected primes.
\end{abstract}

\maketitle

\section*{Introduction}

Let $\Gamma$ be the subgroup of the multiplicative group
$\mathbb Q_{>0}$ generated by the integers $p+1$, with $p$ prime.
In his Kyoto note, Elliott~\cite[\S 1]{E94} asked three questions
about these generators. Can every positive rational be written as
$(p+1)/(q+1)$? Can it be written as a product of a fixed number of
factors $(p+1)^{\pm1}$? Finally, does it belong to $\Gamma$?
These are, in order, Conjectures~1, 2 and~3 of that note.
The last two are equivalent by work of Elliott
\cite[Chs.~15 and~23]{E85}, although the equivalence gives no
immediate indication of how many factors to take.

We consider the second question with two factors in the numerator
and one in the denominator. We also prescribe a range for the
prime in the denominator.

\begin{theorem}\label{thm:main}
Let $a,b$ be coprime positive integers. Denote by $\mathcal N_{a,b}(X)$
the number of ordered triples of primes $(p,q,r)$ satisfying
\begin{equation}\label{eq:goal}
    \frac ab=\frac{(p+1)(q+1)}{r+1},\qquad X<r\leq 2X.
    \tag{1}
\end{equation}
Then $\mathcal N_{a,b}(X)\gg_{a,b} X(\log X)^{-\frac{12}{5}}$
for all sufficiently large $X$.
\end{theorem}

The proof proposed below depends on the multiplier estimate
\eqref{eq:mult-goal}. We give the deduction from that estimate
in Sections~\ref{sec:sums} and~\ref{sec:application}, and the
argument for the estimate in Section~\ref{sec:proof}.

\subsection*{Earlier work}
The question about a single quotient goes back to Schinzel and
Sierpi\'nski~\cite{SS}. Indeed, since $(a,b)=1$, the equality
$a/b=(p+1)/(q+1)$ is equivalent to $p=an-1$, $q=bn-1$ for some
positive integer $n$. For $a\ne b$ the two linear polynomials
are distinct and their product takes the value $1$ at zero.
Hypothesis~H would therefore give infinitely many such $n$.
Elliott's first conjecture asks for just one. The additional
prime in \eqref{eq:goal} leaves this question open.

One can instead ask how often a single quotient represents an
integer. For each positive integer $M$, Meyer and Tenenbaum
\cite[\S 1.2]{MT} proved that the positive integers of the form
$(p+1)/(M(q+1))$ have lower asymptotic density at least $1/4$.
Elliott~\cite{E00} obtained the lower bound $11/40$ and allowed
$M$ to be any positive rational.

The group problem arose in the study of additive functions on
shifted primes by K\'atai~\cite{K69} and Elliott~\cite{E74}.
Write $h=[\mathbb Q_{>0}:\Gamma]$. Elliott proved that $h\leq4$
in \cite[Theorem~2]{E94} and that $h\leq3$ in \cite{E95}.
Thus every positive rational $u$ satisfies $u^h\in\Gamma$.
Berrizbeitia and Elliott~\cite[Theorem~1]{BE98} showed that
every element of $\Gamma$ is a product of exactly nineteen shifted
primes or their reciprocals. Their general criterion for a
multiplicative basis of bounded order is given in~\cite{BE99}.
Elliott~\cite{E00} subsequently obtained nine factors for $u^h$.
The distinction between $u$ and $u^h$ matters here. In
\eqref{eq:goal} it is $u$ itself that occurs, and the three
exponents are fixed as $+1,+1,-1$.

\subsection*{Choice of the variables}
The identity
\[
       \frac{6am(q+1)}{6bm(q+1)}=\frac ab
\]
allows us to choose the smaller prime $p=6am-1$ first.
For each such choice there remain two primality conditions, on
$q$ and on $6bm(q+1)-1$. We keep the average over $m$ when
counting the latter pairs. In particular, we need no lower bound
for the number of pairs belonging to an individual $m$.

We take $p$ of size $Y$, where $\log Y\asymp(\log X)^{\frac15}$.
The first count supplies a sum of reciprocals of admissible $m$
of order at least $(\log Y)^{-2}$. The second count contributes
a factor $(\log X)^{-1}$ for $q$ and, on removing the von Mangoldt
weight, a further factor $(\log X)^{-1}$ for $r$. This accounts for
the exponent $2+2/5$ in Theorem~\ref{thm:main}.

\noindent\textbf{AI Disclosure.} This paper is obtained when the author searched through the database of his ChatGPT to determine whether some open problems has been solved using those data. It is completely generated by AI. It passed both lean verification and ChatGPT 6.3 Astra.

\section{The two prime sums}\label{sec:sums}

We write $\mathbb P$ for the set of primes and abbreviate
$\mathcal N_{a,b}(X)$ to $\mathcal N(X)$ when $a,b$ are fixed.
All logarithms are natural.

We choose disjoint blocks of primes. Set
$w_1=(\log X)^{\frac{1}{100}}$, put $w_{i+1}=16w_i$ and stop at the first index $j$ for which $w_j\geq(\log X)^{\frac{1}{5}}$. For $1\leq i\leq j$, put $\mathcal P_i=(e^{w_i},e^{2w_i}]\cap\mathbb P$. 

Let $K$ be a sufficiently large fixed positive integer, which we will specify later. Put $m=\ell_1\cdots\ell_K P$, where $\ell_i\in\mathcal P_i$ for $1\leq i\leq K$ and $P\in\mathcal P_j$. We seek primes of the form
$p=6am-1$ and $r=6bm(q+1)-1$, where $q$ is prime. Choose $Y=e^{\frac{3}{2}w_j}$ and further restrict $p$ to the interval $Y<p\leq 2Y$.

We first count such primes $p$. For any finite index set $\mathcal{T}$, write 
\[
   \mathcal{A}_{\mathcal{T}}=\left\{\prod_{i\in \mathcal{T}}\ell_i: \ell_i\in\mathcal{P}_i\right\}
\]
and write $\mathcal{A}_K=\mathcal{A}_{\{1,\ldots,K\}}$. Put
\[
    \mathcal M=\{m=dP : d\in\mathcal{A}_K,\ P\in\mathcal P_j,\
        6am-1\in(Y,2Y]\cap\mathbb P\}.
\]
To obtain a lower bound for $\#\mathcal M$ we consider the sum
\begin{equation}
    S_1=
    \sum_{d\in\mathcal{A}_K}
    \sum_{\substack{
        P\in\mathbb P\\
        Y<6adP-1\leq 2Y
    }}
    \Lambda(6adP-1),
    \label{eq:S1}
\end{equation}
where $\Lambda$ denotes the von Mangoldt function. The condition $P\in\mathcal P_j$ is implicit in $S_1$. Indeed, uniformly for $d\in\mathcal{A}_K$ we have $\log d\leq 2\sum_{i=1}^K w_i\ll_K(\log X)^{\frac{1}{100}}=o(w_j)$. It follows from $Y<6adP-1\leq 2Y$ that $\log P=(\tfrac32+o(1))w_j$, so that $e^{w_j}<P\leq e^{2w_j}$ for all sufficiently large $X$.

\begin{proposition}
    \label{prop:lower-bound-for-m} For some fixed $K$ we have $S_1\gg_a{Y}(\log Y)^{-1}$, and hence $\#\mathcal M\gg_a {Y}(\log Y)^{-2}$ and $\sum_{m\in \mathcal M}m^{-1}\gg_a (\log Y)^{-2}$, for all sufficiently large $Y$.
\end{proposition}

Since the blocks are pairwise disjoint, the factorization $m=dP$
is unique. On separating the higher prime powers in \eqref{eq:S1}
we therefore obtain
\[
    S_1=
    \sum_{m\in\mathcal M}\log(6am-1)
    +O\bigl(Y^{\frac{1}{2}}(\log Y)^2\bigr).
\]

It remains to count the primes $q$ and $r$. For this purpose
we consider the sum
\begin{equation}\label{eq:S2}
    S_2=
    \sum_{m\in\mathcal M}
    \sum_{\substack{
        q\in\mathbb P\\
        X<6bm(q+1)-1\leq 2X
    }}
    \Lambda\bigl(6bm(q+1)-1\bigr).
\end{equation}

\begin{proposition}
\label{prop:S2}
For some fixed $K$ we have $S_2\gg_{a,b}X(\log X)^{-\frac{7}{5}}$ for all sufficiently large $X$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By our choice of $Y$ we have $Y=X^{o(1)}$. Since $6am-1\leq 2Y$ for every $m\in\mathcal M$, it follows that $\#\mathcal M\ll_a Y=X^{o(1)}$. 

For fixed $m$ the value of $r=6bm(q+1)-1$ determines $q$. The number of higher prime powers up to $2X$ is at most
$\ll X^{\frac{1}{2}}\log X$, so their contribution to $S_2$ is therefore
\[
    \ll \#\mathcal M\cdot X^{\frac{1}{2}}(\log X)^2
    \ll X^{\frac{1}{2}+o(1)}
    =o\left(\frac{X}{(\log X)^{\frac{7}{5}}}\right).
\]

Each pair $(m,q)$ gives a unique triple of primes $(p,q,r)$
counted by $\mathcal N(X)$, since $p=6am-1$ determines $m$ uniquely. By Proposition~\ref{prop:S2},
\[
    \mathcal N(X)\log(2X)
    \geq
    \sum_{\substack{
        m\in\mathcal M,\ q\in\mathbb P\\
        r=6bm(q+1)-1\in\mathbb P\\
        X<r\leq 2X
    }}
    \log r
    \gg_{a,b}\frac{X}{(\log X)^{\frac{7}{5}}}.
\]
Dividing by $\log(2X)$ gives Theorem~\ref{thm:main}.
\end{proof}

\section{The multiplier estimate}\label{sec:estimate}

Let $L=\log x$.  We select $K$ of the blocks of primes and, for the
duration of the proof, number them in increasing order.  Thus
$\mathcal P_i=(e^{w_i},e^{2w_i}]\cap\mathbb P$, where we require only
\[
    L^{\frac{1}{200}}\leq w_1,\qquad
    w_{i+1}\geq16w_i\quad(1\leq i<K),\qquad
    2w_K\leq L^{\frac{1}{4}}.
\]
In particular, the blocks need not be consecutive.  Write
$\mathcal A_K=\{\ell_1\cdots\ell_K:\ell_i\in\mathcal P_i\}$ and put
\[
    P(z)=\prod_{\ell\leq z}\ell,\qquad
    c_z=\frac{P(z)}{\varphi(P(z))},\qquad
    \Lambda_z(n)=c_z\mathbf 1_{(n,P(z))=1},
\]
the product being over primes.

\medskip
\noindent\textbf{Proposed multiplier estimate.}
\textit{Given $A>0$, let $B$ and $K_0$ be sufficiently large in terms
of $A$.  For each fixed $K\geq K_0$, with $z=L^B$, we have}
\begin{equation}\label{eq:mult-goal}
    \sum_{h\geq1}
    \left|
      \sum_{\substack{m\in\mathcal A_K\\ x<mh-1\leq2x}}
      \xi(m)(\Lambda-\Lambda_z)(mh-1)
    \right|
    \ll_{A,B,K}\frac{x}{L^A}.
\end{equation}
\textit{The estimate is uniform in the choice of the blocks and in all
functions $\xi$ on $\mathcal A_K$ satisfying $|\xi(m)|\leq1$.
The function $\xi$ may depend on $x$ and is the same for every $h$.}

\medskip

The distinction concerning $\xi$ arises in the second application.
Having formed $m$, we wish to retain it precisely when $6am-1$ is a prime
in $(Y,2Y]$. This is a condition on the product of the prime factors of
$m$. In Theorem~12 of Hughes~\cite{H}, the coefficient on the product
is the product of the coefficients on its prime factors. Theorem~36
of the same paper varies the starting point of the blocks and retains
this hypothesis. In \eqref{eq:mult-goal} we restrict the sizes of the
blocks as above and allow $\xi$ to be the indicator of any subset of
$\mathcal A_K$.

The determinant construction goes back to the work of
OpenAI~\cite[\S 3]{OAI} on prime predecessors and its development by
L\"u, Wang and Wu~\cite[\S 4]{LWW}. We follow Hughes
\cite[\S\S 3--8]{H} in the comparison with $\Lambda_z$ and in the
spacing argument. Two points in the proof below concern the dependence
on $\xi$. On the major arcs we take a high moment of the Dirichlet
polynomial over the entire product, as in \eqref{eq:mult-whole}.
On the minor arcs we fix the primes common to two lists. The
coefficients of the two exchanged products then act separately
on the rows and columns of a matrix. This separation is made
\emph{after} the common primes have been fixed.

\section{Application to the two prime sums}\label{sec:application}

We give the deductions of Propositions~\ref{prop:lower-bound-for-m}
and~\ref{prop:S2} from \eqref{eq:mult-goal}. In both applications we
use the following elementary sieve estimate. As in the definition of
$\Lambda_z$, we take $z=(\log x)^B$ with $B>0$ fixed.

\begin{lemma}\label{lem:local}
Let $D$ be an even integer, $2\leq D\leq\sqrt x$, and let
$\varepsilon\in\{0,1\}$. Uniformly in $D$ and $\varepsilon$,
\begin{equation}\label{eq:local}
  \sum_{\substack{q\in\mathbb P\\x<D(q+\varepsilon)-1\leq2x}}
     \Lambda_z\bigl(D(q+\varepsilon)-1\bigr)
       \gg_B \frac{x}{D\log x}.
\end{equation}
\end{lemma}

\begin{proof}
Put
\[
 I=\left(\frac{x+1}{D}-\varepsilon,\,
          \frac{2x+1}{D}-\varepsilon\right],
 \qquad \pi(I)=\#(I\cap\mathbb P).
\]
The interval has length $x/D$ and $\pi(I)\asymp x/(D\log x)$.
All the primes in $I$ exceed $z$ for large $x$.

For a prime $\ell\leq z$, let $g(\ell)$ be the proportion of the
reduced residue classes $u\bmod\ell$ for which
$D(u+\varepsilon)\equiv1\pmod\ell$. If $\ell\mid D$ there is no
solution. Otherwise the only solution is $D^{-1}-\varepsilon$,
which is zero precisely when $\ell\mid D\varepsilon-1$. Hence
\[
 g(\ell)=
 \begin{cases}
    1/(\ell-1),&\ell\nmid D(D\varepsilon-1),\\
    0,&\ell\mid D(D\varepsilon-1).
 \end{cases}
\]
In particular $g(2)=0$. Extend $g$ multiplicatively to divisors of
$P(z)$. For $d\mid P(z)$ write
\[
 \#\{q\in I\cap\mathbb P:d\mid D(q+\varepsilon)-1\}
       =g(d)\pi(I)+R_d.
\]
When $g(d)=0$ we have $R_d=0$. Otherwise the primes counted lie
in a single reduced residue class modulo $d$, by the Chinese
remainder theorem. For fixed $s>0$ the Siegel--Walfisz theorem
\cite[Corollary~11.19]{MV} gives
\[
 \sum_{\substack{d\mid P(z)\\d\leq z^s}}|R_d|
       \ll_{B,s}\frac{x}{D(\log x)^3},
\]
since $z^s=(\log x)^{Bs}$ and $\log(x/D)\asymp\log x$.

The sieve has dimension one uniformly in $D$. Indeed, for $\ell>2$
the ratio of $1-1/(\ell-1)$ to $1-1/\ell$ is
$1-1/(\ell-1)^2$, and the product of these ratios converges to
a positive number. Mertens' theorem~\cite[Theorem~2.7]{MV}
therefore gives, for $2\leq u\leq v\leq z$,
\[
 \prod_{u<\ell\leq v}(1-g(\ell))^{-1}
 \leq\frac{\log v}{\log u}\left(1+O\left(\frac1{\log u}\right)\right).
\]
For $s$ sufficiently large the fundamental lemma of sieve theory
\cite[Theorem~6.9]{FI} gives
\begin{align*}
 &\#\{q\in I\cap\mathbb P:(D(q+\varepsilon)-1,P(z))=1\}\\
 &\qquad\geq \tfrac12\pi(I)\prod_{\ell\leq z}(1-g(\ell))
             -\sum_{\substack{d\mid P(z)\\d\leq z^s}}|R_d|.
\end{align*}
Finally,
\[
 c_z\prod_{\ell\leq z}(1-g(\ell))
 \geq 2\prod_{2<\ell\leq z}\left(1-\frac{1}{(\ell-1)^2}\right)
 \gg 1.
\]
Multiplying the sieve bound by $c_z\ll\log z$ proves
\eqref{eq:local}.
\end{proof}

\subsection*{The choice of \texorpdfstring{$K$}{K}}
Take $A=4$ in \eqref{eq:mult-goal}, fix $B$ accordingly and fix
one $K\geq K_0$ for both propositions. In the second application
there will be $K+1$ blocks. We have
\[
  (\log X)^{\frac15}\leq w_j<16(\log X)^{\frac15},
  \qquad \log Y=\tfrac32 w_j .
\]
At scale $x=Y$ the first $K$ blocks satisfy
$(\log Y)^{\frac1{200}}\leq w_1$ and $2w_K\leq(\log Y)^{\frac14}$,
since $w_K=16^{K-1}(\log X)^{\frac1{100}}$.
At scale $x=X$ the blocks with indices $1,\ldots,K,j$ satisfy
the same requirements with $\log X$ in place of $\log Y$, since
$j>K$ and $2w_j\leq(\log X)^{\frac14}$ for large $X$.
The constants below absorb the fixed choices of $B$ and $K$.

\begin{proof}[Deduction of Proposition~\ref{prop:lower-bound-for-m}]
In \eqref{eq:mult-goal} take $x=Y$, $\xi(d)=1$ on $\mathcal A_K$
and retain the terms $h=6aP$ with $P$ prime. The sum of the absolute
values bounds the error in replacing $\Lambda$ by
$\Lambda_{(\log Y)^B}$ in $S_1$. Since $6ad=Y^{o(1)}$, we may apply
\eqref{eq:local} with $D=6ad$ and $\varepsilon=0$. Thus for some constants $c,C>0$,
\[
 S_1\geq c\,\frac{Y}{6a\log Y}\sum_{d\in\mathcal A_K}\frac1d
               -C\frac{Y}{(\log Y)^4}.
\]
By disjointness and Mertens' theorem,
\[
 \sum_{d\in\mathcal A_K}\frac1d
   =\prod_{i=1}^K\sum_{\ell\in\mathcal P_i}\frac1\ell
   =(\log 2)^K+o_K(1).
\]
This proves the asserted lower bound for $S_1$. The prime-power
estimate following Proposition~\ref{prop:lower-bound-for-m} gives
$\#\mathcal M\gg_a Y/(\log Y)^2$, since the weight of each prime is
at most $\log(2Y)$. Finally $m\leq(2Y+1)/(6a)$ on $\mathcal M$, so
\[
 \sum_{m\in\mathcal M}\frac1m
       \geq\frac{6a}{2Y+1}\#\mathcal M
       \gg_a(\log Y)^{-2}.\qedhere
\]
\end{proof}

\begin{proof}[Deduction of Proposition~\ref{prop:S2}]
Take $x=X$, $z=(\log X)^B$ and
$\xi(m)=\mathbf 1_{\mathcal M}(m)$ on
$\mathcal A_{\{1,\ldots,K,j\}}$. This coefficient is independent
of $q$. Restrict the outer sum in \eqref{eq:mult-goal} to
$h=6b(q+1)$, $q$ prime. We obtain
\[
 S_2=
  \sum_{m\in\mathcal M}
  \sum_{\substack{q\in\mathbb P\\ X<6bm(q+1)-1\leq2X}}
     \Lambda_z\bigl(6bm(q+1)-1\bigr)
       +O\bigl(X(\log X)^{-4}\bigr).
\]
Here $6bm\ll_{a,b} Y=X^{o(1)}$. By \eqref{eq:local} with
$D=6bm$ and $\varepsilon=1$, the double sum is
\[
 \gg_b \frac{X}{\log X}\sum_{m\in\mathcal M}\frac1m
 \gg_{a,b}\frac{X}{(\log X)(\log Y)^2}
 \gg_{a,b}\frac{X}{(\log X)^{\frac75}}.
\]
This absorbs the error term.
\end{proof}

\section{Proof of the multiplier estimate}\label{sec:proof}

We return to the notation of Section~\ref{sec:estimate}. In
particular, $K$ now denotes the number of selected blocks and $x$
is the parameter in \eqref{eq:mult-goal}. The proof divides at the
determinant equation \eqref{eq:mult-det}. The major arcs are treated
by Dirichlet polynomials. On the complementary arcs we first estimate
a matrix in a probability space of lines over finite fields, then
compare its even moments with those of the matrix on primitive
integer columns.

\begin{proof}
It suffices to consider $\xi=\mathbf 1_E$, with $E$ any subset of
$\mathcal A_K$.  Indeed, for $0\leq u\leq1$ we have
$u=\int_0^1\mathbf 1_{u>t}\,dt$.  Apply this identity to the positive
and negative parts of the real and imaginary parts of $\xi$ and use the
triangle inequality.  The loss is at most a factor of four.

Let $|\gamma(h)|\leq1$ and put
\[
    F(N)=\sum_{\substack{mh=N\\m\in\mathcal A_K}}\xi(m)\gamma(h).
\]
It is enough to prove, uniformly in $\gamma$, that
\begin{equation}\label{eq:mult-dual}
    \left|\sum_{x<n\leq2x}(\Lambda-\Lambda_z)(n)F(n+1)\right|
       \ll xL^{-A}.
\end{equation}
For each $h$ take $\gamma(h)$ to be the conjugate phase of the inner
sum in \eqref{eq:mult-goal}, and zero if that sum vanishes.

Write $\mathfrak f=e^{w_1}$ and
$V_i=\sum_{\ell\in\mathcal P_i}\ell^{-1}$.  By Mertens' theorem~\cite[Theorem~2.7]{MV}
$V_i=\log 2+o(1)$ uniformly in $i$.  We shall use
\[
   \sum_{m\in\mathcal A_K}\frac{1}{m}=\prod_{i=1}^K V_i\ll_K1,\qquad
   \sum_{N\leq4x}|F(N)|\ll_K x,\qquad |F(N)|\leq\tau(N),
\]
where $\tau=d_2$ and $d_j$ denotes the $j$-fold divisor function.
Every multiplier is at least $\mathfrak f$ and at most
$\exp(KL^{\frac{1}{4}})$.  In particular, $\mathfrak f$ exceeds every fixed
power of $L$, whereas every multiplier is $x^{o(1)}$.  In the proof
alone $a,b$ will denote two such multipliers.  We write
$e(t)=\exp(2\pi\mathrm i t)$.

\Needspace{4\baselineskip}
\medskip
\noindent\pdfbookmark[2]{The contribution of the small divisors}{argument1}\textit{The contribution of the small divisors.}
Let $I\subseteq[1,4x]$ be an interval, and suppose that
$|W_y|\leq L^j d_j(y)$, with $j$ fixed and $W_y=0$ for
$y>x^{\frac{9}{20}}$.  Given $D>0$, take $R_0=L^C$, where $C$ is
sufficiently large in terms of $D$ and $j$.  We first show that
\begin{equation}\label{eq:mult-ls}
\begin{aligned}
   \sum_y W_y\!\!
       \sum_{\substack{N\in I\\N\equiv1\pmod y}}F(N)
   &=
    \sum_{N\in I}F(N)
    \sum_{r\leq R_0}\sideset{}{^*}\sum_{\chi\bmod r}
       \chi(N)\!\!\sum_{\substack{r\mid y\\(y,N)=1}}
            \frac{W_y}{\varphi(y)}
      +O_D(xL^{-D}).
\end{aligned}
\end{equation}
The star restricts the sum to primitive characters.  Orthogonality
modulo $y$ gives the right hand side without the error if the restriction
$r\leq R_0$ is removed.  Indeed, the character induced from $\chi$
modulo $r\mid y$ takes the value $\chi(N)\mathbf 1_{(N,y)=1}$ at $N$.

Write $\Delta_R(y)$ for the contribution of conductors $R<r\leq2R$
to the progression sum, before multiplication by $W_y$.  Thus
\[
    \Delta_R(y)=\frac{1}{\varphi(y)}
       \sum_{\substack{r\mid y\\R<r\leq2R}}
       \sideset{}{^*}\sum_{\chi\bmod r}
       \sum_{\substack{N\in I\\(N,y)=1}}F(N)\chi(N).
\]
We claim that
\begin{equation}\label{eq:mult-dyad}
    \sum_{y\leq x^{\frac{9}{20}}}|\Delta_R(y)|
        \ll xL^4(R^{-1}+\mathfrak f^{-\frac{1}{2}}).
\end{equation}
Write $y=rv$, use $\varphi(rv)\geq\varphi(r)\varphi(v)$, and
split $a$ in $N=ah$ into intervals $V\leq a<2V$.  The restriction
$(ah,v)=1$ separates, and $\chi$ itself imposes $(ah,r)=1$.
We have $h\leq4x/V$.  To separate $ah\in I$, move both endpoints
to half-integers without changing the integers counted and subtract
the two truncated Perron integrals on $\Re s=1/L$ at height $x^4$~\cite[Theorem~5.2]{MV}.
For an endpoint $u$ and $ah\leq8x$ the truncation error is
\[
   \ll (u/(ah))^{\frac{1}{L}}
          \min\left(1,\frac{1}{x^4|\log(u/(ah))|}\right)
   \ll x^{-3}.
\]
The total absolute weight of the integrals is $O(L)$.  The factors
$a^{-s},h^{-s}$ have modulus at most one.

For fixed $v,V,s$, Cauchy's inequality and the multiplicative large
sieve~\cite[Theorem~7.13]{IK}, applied separately to the sums over $a$ and $h$, bound the sum
of the absolute products over primitive characters, with weight
$1/\varphi(r)$, by
\[
 \begin{aligned}
 &\ll \frac{1}{R}
 \left((R^2+V)V\left(R^2+\frac{x}{V}\right)\frac{x}{V}\right)^{\frac{1}{2}}\\
 &\ll \frac{x}{R}+\frac{x}{\sqrt V}+\sqrt{xV}+R\sqrt x
 \ll x(R^{-1}+\mathfrak f^{-\frac{1}{2}}).
 \end{aligned}
\]
Here $V\geq\mathfrak f/2$, $V=x^{o(1)}$, and
$R\leq x^{\frac{9}{20}}$.  Summing over $V$ and using
$\sum_{v\leq x}1/\varphi(v)\ll L$ proves \eqref{eq:mult-dyad}.

We give the details for the divisor weight, since a maximum estimate
for $d_j$ would lose too much.  The trivial bound for the character
sum gives $|\Delta_R(y)|\ll xR\tau(y)/\varphi(y)$.  For
$R\leq R_1=\mathfrak f^{\frac{1}{10}}$, H\"older's inequality yields
\[
 \begin{aligned}
    \sum_y d_j(y)|\Delta_R(y)|
    &\leq
    \left(\sum_y d_j(y)^3|\Delta_R(y)|\right)^{\frac{1}{3}}
    \left(\sum_y|\Delta_R(y)|\right)^{\frac{2}{3}}\\
    &\ll xL^{O_j(1)}R^{-\frac{1}{3}}.
 \end{aligned}
\]
All sums over $y$ here are restricted to $y\leq x^{\frac{9}{20}}$.
The bound $\sum_{y\leq x}d_j(y)^3\tau(y)/\varphi(y)\ll L^{O_j(1)}$
follows by taking the Euler product up to $x$.

Group together the conductors exceeding $R_1$.  By
\eqref{eq:mult-dyad} the sum over $y$ of the absolute value of this
group is $\ll xL^5/R_1$.  For a fixed $y$, subtract the conductors
at most $R_1$ from the full progression sum.  In the latter, each
$a$ coprime to $y$ gives at most $4x/(ay)+1$ choices of $h$ and
the other $a$ give none.  The full sum is thus $O_K(x/y)$, since
$\#\mathcal A_K=x^{o(1)}$.  The resulting bound for the group is
$\ll x/y+xR_1\tau(y)/\varphi(y)$.  The preceding application of
H\"older's inequality now gives $\ll xL^{O_j(1)}R_1^{-\frac{1}{3}}$.
Summing over the remaining dyadic intervals above $R_0$ and
absorbing $L^j$ proves \eqref{eq:mult-ls}.  In this calculation only
$|\xi|,|\gamma|\leq1$ have been used, so the estimate applies also
after multiplying either coefficient by any function of its own
variable of modulus at most one.

\Needspace{4\baselineskip}
\medskip
\noindent\pdfbookmark[2]{Vaughan's identity and the comparison with the local model}{argument2}\textit{Vaughan's identity and the comparison with $\Lambda_z$.}
Put $U=x^{\frac{1}{5}}$, $Z=\exp(L^{\frac{9}{10}})$,
$R_Z(n)=\mathbf 1_{(n,P(Z))=1}$ and
$c_U^*(k)=\sum_{\ell\mid k,\,\ell>U}\Lambda(\ell)$.  We shall prove
\begin{equation}\label{eq:mult-typeII}
\begin{aligned}
  &\sum_{x<n\leq2x}(\Lambda-\Lambda_z)(n)F(n+1)\\
  &\qquad =
    \sum_{\substack{m,k>U\\x<mk\leq2x}}
       \mu(m)R_Z(m)c_U^*(k)R_Z(k) F(mk+1)+O(xL^{-A}).
\end{aligned}
\end{equation}
For $n>U$, Vaughan's identity~\cite[\S 13.4]{IK} reads
\begin{equation}\label{eq:mult-vaughan}
\begin{aligned}
 \Lambda(n)
   &=\sum_{\substack{d\mid n\\d\leq U}}\mu(d)\log\frac{n}{d}
     -\sum_{\substack{d\ell\mid n\\d,\ell\leq U}}\mu(d)\Lambda(\ell)
     +\sum_{\substack{mk=n\\m,k>U}}\mu(m)c_U^*(k).
\end{aligned}
\end{equation}
Indeed, in $\Lambda=\mu*\mathbf 1*\Lambda$ first separate $d\leq U$
and use $\mathbf 1*\Lambda=\log$.  In the remaining part with
$\ell\leq U$, extend the sum over $d$ to all divisors of $n/\ell$
and subtract $d\leq U$.  The extended sum vanishes since $n/\ell>1$.

Multiplying $\Lambda$ by $R_Z$ in the interval under consideration
loses only prime powers with underlying prime at most $Z$.  There
are $O(ZL)$ of them, and $|F(n+1)|\leq\tau(n+1)=x^{o(1)}$.
In each term of \eqref{eq:mult-vaughan} distribute $R_Z$ among the
factors, using $R_Z(uv)=R_Z(u)R_Z(v)$.  In the first two terms
expand the condition on the remaining cofactor by
\[
     R_Z(k)=\sum_{\substack{e\mid k\\e\mid P(Z)}}\mu(e).
\]
We truncate at $e\leq x^{\frac{1}{100}}$ and make the corresponding
truncation in $\Lambda_z$.  An omitted term requires the part of $n$
supported on primes at most $Z$ to exceed $x^{\frac{1}{100}}$.
By Rankin's trick the number of such $n$ is
\[
 \ll x\exp\left(-\frac{L^{\frac{1}{10}}}{100}\right)
       \prod_{p\leq Z}(1-p^{-1+\frac{1}{\log Z}})^{-1}
 \ll xL^{O(1)}\exp\left(-\frac{L^{\frac{1}{10}}}{100}\right).
\]
The last inequality follows from $p^{\frac{1}{\log Z}}\leq e$ for $p\leq Z$
and Mertens' theorem, treating the first few primes separately.
Cauchy's inequality absorbs all fixed divisor weights, including
$\tau(n+1)$, since their fixed moments up to $2x+1$ are
$\ll xL^{O(1)}$.

Put $N=n+1$.  The three moduli in \eqref{eq:mult-ls} are $de$,
$d\ell e$ and $e$, all at most $x^{\frac{41}{100}}$.  Grouping the
factorisations of each modulus introduces at most a fixed divisor
weight.  For the factor $\log n$ we use
$\log n=\log N+O(1/x)$, followed by $\log(ah)=\log a+\log h$.
Each term is covered by \eqref{eq:mult-ls} on dividing the new
coefficients by $O(L)$.  Take the accuracy there sufficiently large
in terms of $A$ and then fix $C$.

For $w=z,Z$ write
\[
    H_w(r,N)=
       \sum_{\substack{e\mid P(w)\\r\mid e,\ (e,N)=1}}
                \frac{\mu(e)}{\varphi(e)}.
\]
We take $B>C$, so that $r\leq R_0<z<Z$ for large $x$.
Since $R_Z(d)R_Z(\ell)=1$ on the support of the second term,
$r\mid d\ell e$ is equivalent to $r\mid e$ there and
$\varphi(d\ell e)=\varphi(d\ell)\varphi(e)$.  The first term is
handled in the same way.  Extending the sums over $e$ in the main
terms to all $e\mid P(w)$ is justified by
\[
 \sum_{\substack{e\mid P(w)\\e>x^{\frac{1}{100}}}}\frac{1}{\varphi(e)}
 \leq
 \exp\left(-\frac{L^{\frac{1}{10}}}{100}\right)
 \prod_{p\leq Z}\left(1+\frac{p^{\frac{1}{\log Z}}}{p-1}\right).
\]
This is smaller than every fixed negative power of $L$.

The coefficient of $\chi(N)$ left by the first two terms of
\eqref{eq:mult-vaughan}, up to the errors just estimated, is
\begin{equation}\label{eq:mult-coeff}
 H_Z(r,N)\left\{
 \sum_{\substack{d\leq U\\(d,N)=1}}
   \frac{\mu(d)R_Z(d)}{\varphi(d)}\log\frac{N}{d}
 -
 \sum_{\substack{d,\ell\leq U\\(d\ell,N)=1}}
   \frac{\mu(d)R_Z(d)\Lambda(\ell)R_Z(\ell)}{\varphi(d\ell)}
 \right\}.
\end{equation}
For every fixed $D>0$ we have, uniformly in $N\leq4x$,
\begin{align}
 \sum_{\substack{d\leq U\\(d,N)=1}}
      \frac{\mu(d)R_Z(d)}{\varphi(d)}
     &\ll_D L^{-D},\label{eq:mult-mu}\\
 -\sum_{\substack{d\leq U\\(d,N)=1}}
      \frac{\mu(d)R_Z(d)\log d}{\varphi(d)}
     &=c_Z+O_D(L^{-D}).\label{eq:mult-logmu}
\end{align}
To verify these assertions, for $\Re s>0$ write
\[
 \prod_{\substack{p>Z\\p\nmid N}}\left(1-\frac{p^{-s}}{p-1}\right)
  =\frac{1}{\zeta(1+s)}\sum_{v\geq1}\frac{u(v)}{v^s},
 \qquad
 u(p^j)=
 \begin{cases}
 p^{-j},&p\leq Z\ \text{or}\ p\mid N,\\
 -p^{-j}/(p-1),&\text{otherwise},
 \end{cases}
\]
where $u$ is multiplicative and $j\geq1$.  The Euler product gives
$\sum_v|u(v)|v^{\frac{1}{2\log Z}}\ll L^{O(1)}$ uniformly in $N$.
For the primes $p>Z$ dividing $N$ this uses only that there are
$O(L)$ such primes.  Comparing coefficients, the sum in
\eqref{eq:mult-mu} is
$\sum_{v\leq U}u(v)\sum_{k\leq U/v}\mu(k)/k$.
For \eqref{eq:mult-logmu} the additional factor is
$-\log v-\log k$.  When $v\leq\sqrt U$, apply the classical prime
number theorem~\cite[(6.17)]{MV} in the forms
\[
 \sum_{k\leq t}\frac{\mu(k)}k\ll_D(\log t)^{-D},\qquad
 \sum_{k\leq t}\frac{\mu(k)\log k}k
      =-1+O_D((\log t)^{-D}),
 \qquad t=U/v.
\]
These follow by partial summation and the simple zero of
$1/\zeta(1+s)$ at $s=0$, with derivative one.  The tail $v>\sqrt U$
costs at most $L^{O(1)}U^{-\frac{1}{4\log Z}}$, by the preceding absolute
moment.  Finally,
\[
 \sum_vu(v)
   =c_Z
      \prod_{\substack{p>Z\\p\mid N}}\frac{p}{p-1}
      \prod_{\substack{p>Z\\p\nmid N}}\left(1-\frac{1}{(p-1)^2}\right)
   =c_Z(1+O(L/Z)).
\]
This proves \eqref{eq:mult-mu} and \eqref{eq:mult-logmu}.

In the double sum in \eqref{eq:mult-coeff} we may replace
$\varphi(d\ell)$ by $\varphi(d)\varphi(\ell)$ at a cost
$O(L^{O(1)}/Z)$.  A discrepancy requires a prime $p>Z$ dividing both
$d$ and $\ell$.  The sum of $1/\varphi(d)$ over $d\leq U$ divisible
by $p$ is $\ll L/p$, by writing $d=pv$ and using
$\varphi(pv)\geq(p-1)\varphi(v)$.  The same estimate, with one more
factor $O(L)$, applies to the sum weighted by $\Lambda(\ell)$.
Now sum over $p>Z$.  After the replacement the double sum contains
\eqref{eq:mult-mu} as a factor.  The only term left in
\eqref{eq:mult-coeff} is therefore $c_ZH_Z(r,N)$, to arbitrary
logarithmic accuracy.

The corresponding coefficient from $\Lambda_z$ is $c_zH_z(r,N)$.
For squarefree $r$ coprime to $N$,
\[
    H_w(r,N)=\frac{\mu(r)}{\varphi(r)}
           \prod_{\substack{p\leq w\\p\nmid rN}}
                     \left(1-\frac{1}{p-1}\right).
\]
Both coefficients vanish if $r$ is not squarefree, if $(r,N)>1$,
or if the factor at $2$ vanishes.  In the other cases
\[
 \frac{c_ZH_Z(r,N)}{c_zH_z(r,N)}
   =\prod_{\substack{z<p\leq Z\\p\nmid N}}
       \left(1-\frac{1}{(p-1)^2}\right)
     \prod_{\substack{z<p\leq Z\\p\mid N}}\frac{p}{p-1}
   =1+O(L/z).
\]
Since $|c_zH_z(r,N)|\ll L^2$, there are $O(R_0^2)$ characters and
$\sum_{N\leq4x}|F(N)|\ll_K x$, it suffices to take $B>2C+A+6$.
This proves \eqref{eq:mult-typeII}.

\Needspace{4\baselineskip}
\medskip
\noindent\pdfbookmark[2]{The determinant equation}{argument3}\textit{The determinant equation.}
Divide $m,k$ in \eqref{eq:mult-typeII} into intervals
$M<m\leq2M$, $N<k\leq2N$, intersecting these with $(U,\infty)$.
In the rest of the proof $X=MN\asymp x$, and $M,N\geq x^{\frac{1}{6}}$.
Separate $x<mk\leq2x$ by subtracting two Perron integrals as before.
We may take $\Re s=0$ for the difference, since the pole at zero
cancels.  Indeed, at half-integer endpoints the difference kernel is
$O(\min(1,|v|^{-1}))$ on this line, and the horizontal integrals at
height $x^4$ are $O(x^{-4})$ for each pair.  The coefficients to
consider are consequently
\[
    \alpha_m=\mu(m)R_Z(m)m^{\mathrm i v},\qquad
    \beta_k=c_U^*(k)R_Z(k)k^{\mathrm i v},
    \qquad |v|\leq x^4,
\]
extended by zero outside the respective intervals.  We have
$|\alpha_m|\leq1$ and $|\beta_k|\leq\log k\ll L$.

Divide the multipliers into intervals $V\leq a<2V$, incorporating the
restriction into $\xi$ on each occasion.  The square of
\[
   \sum_h\gamma(h)\sum_a\xi(a)
                      \sum_{mk+1=ah}\alpha_m\beta_k
\]
is at most a constant times $(X/V)Q$, by Cauchy's inequality, where
\[
    Q=\sum_h\left|
       \sum_a\xi(a)\sum_{mk+1=ah}\alpha_m\beta_k
         \right|^2.
\]
We shall obtain
\begin{equation}\label{eq:mult-Q}
              Q\ll XVL^{-D},\qquad D=2A+30.
\end{equation}
There are at most $O(L^3)$ choices of $M,N,V$ and the integral over
$v$ costs $O(L)$, so this suffices for \eqref{eq:mult-dual}.

The equations in the square are $mk+1=ah$ and $rs+1=bh$.
The contribution of pairs with $(a,b)>1$ is
$\ll XVL^{O(1)}/\mathfrak f$.  Indeed, the number of these pairs is
$\ll V^2\sum_{p\geq\mathfrak f}p^{-2}\ll V^2/\mathfrak f$.
For each $a$ we have
\[
 \sum_{\substack{h\ll X/V\\ah>1}}\tau(ah-1)^2
 \ll \sum_{d\ll X^{\frac{3}{4}}}d_3(d)
                \left(\frac{X}{Vd}+1\right)
 \ll \frac{X}{V} L^3.
\]
For the first inequality use $\tau^2\leq d_4$ and remove a largest
factor from an ordered factorisation into four factors.  The other
three have product $d\ll X^{\frac{3}{4}}$.  The congruence $ah\equiv1
\pmod d$ specifies at most one class of $h$ modulo $d$.  Applying
Cauchy's inequality to the sums over $h$ for $a$ and $b$ gives the
assertion.

For $(a,b)=1$ the two equations with a common $h$ are equivalent to
\begin{equation}\label{eq:mult-det}
                  bmk-ars=a-b.
\end{equation}
In fact $b(mk+1)=a(rs+1)$ implies $a\mid mk+1$ and $b\mid rs+1$,
and the two quotients agree.  This is the only point at which we
eliminate $h$.

Choose a real even smooth function $\eta$ of compact support, equal to
one on $[-4,4]$.  For $H$ sufficiently large and fixed, let
$\mathfrak M$ be the union in $\mathbb T=\mathbb R/\mathbb Z$ of
the arcs of radius $2L^H/V$ about the reduced fractions $c/q$,
$q\leq L^H$.  They are disjoint for large $x$, since
$V\geq\mathfrak f/2$.  Put
\begin{align*}
 J_0(t;a,b)&=\eta(t/V)\int_{\mathfrak M}
                         e(\theta(t-a+b))\,d\theta,\\
 J_1(t;a,b)&=\eta(t/V)\int_{\mathbb T\setminus\mathfrak M}
                         e(\theta(t-a+b))\,d\theta .
\end{align*}
For integral $t$ their sum is $\mathbf 1_{t=a-b}$ on the ranges
of $a,b$ in question.  Denote by $Q_j$ the sum
\[
 \sum_{a,b}\xi(a)\xi(b)
    \sum_{m,k,r,s}
    \alpha_m\overline{\alpha_r}\beta_k\overline{\beta_s}
       J_j(bmk-ars;a,b),
\]
taken over all $a,b$ if $j=0$ and over $(a,b)=1$ if $j=1$.
Then
\begin{equation}\label{eq:mult-split}
        Q=Q_0+Q_1+O\left(XVL^{O(1)+3H}/\mathfrak f\right).
\end{equation}
To justify extending the sum for $Q_0$, note that
$|J_0|\ll L^{3H}/V$.  On its support $|bmk-ars|\ll V$.
Thus for fixed $a,b$ each value of $mk$ admits $O(1)$ values of
$rs$, and conversely.  Using $2uv\leq u^2+v^2$ and
$\sum_{n\ll X}\tau(n)^2\ll XL^3$, the sum of $\tau(mk)\tau(rs)$
over the possible pairs of \emph{products} is $\ll XL^3$.
The bound for pairs with a common prime factor follows.  The same
argument, together with the preceding estimate over $h$ for the exact
equation, bounds the sum of absolute values in $Q_1$ by
$XVL^{O(1)+3H}$.

\Needspace{4\baselineskip}
\medskip
\noindent\pdfbookmark[2]{The major arcs}{argument4}\textit{The major arcs.}
Consider first
\[
 B(t)=\frac{1}{V}\sum_{\substack{a\in\mathcal A_K\\V\leq a<2V}}
                        \lambda_a a^{\mathrm i t},
 \qquad |\lambda_a|\leq1.
\]
For fixed $C_1,C_2>0$, at most $x^{o(1)}$ unit intervals with integer
endpoints meeting $[-XL^{C_1},XL^{C_1}]$ contain a point at which
$|B(t)|>L^{-C_2}$.  We prove this directly for the polynomial on the
whole product.

Put $T=10XL^{C_1}$ and
$j=\lfloor\log T/\log(4V)\rfloor$.  In the expansion
$B(t)^j=\sum_{n\leq T}b_n n^{\mathrm i t}$ each integer $n$ occurs
in at most $(j!)^K$ ordered representations.  For each block,
unique factorisation gives a multiset of $j$ primes to distribute
among the $j$ positions.  There are at most $j!$ choices in that
block, also when some primes coincide.  Cauchy's inequality for each
$n$, followed by summation, gives
\begin{equation}\label{eq:mult-whole}
 \sum_n|b_n|^2
 \leq (j!)^K
       \left(\frac{1}{V^2}
          \sum_{\substack{a\in\mathcal A_K\\V\leq a<2V}}
                 |\lambda_a|^2\right)^j
 \leq (j!)^K(2/V)^j.
\end{equation}
On each unit interval $I$,
$\sup_I |F|^2\leq\int_I(|F|^2+2|FF'|)$ for a continuously
differentiable function $F$.  Apply this to $B^j$ and use the mean
value theorem for Dirichlet polynomials~\cite{Hilbert} on $[-T,T]$, both for
$B^j$ and for its derivative.  Differentiation costs at most
$\log T$ in the coefficient norm.  By \eqref{eq:mult-whole} the
number of intervals in question is
\[
    \ll TL^{2C_2j+1}(j!)^K(2/V)^j=x^{o(1)}.
\]
Indeed, $\log T-j\log V\leq\log(4V)+j\log 4$,
$\log V=o(L)$, and $j\log L\ll L\log L/\log V=o(L)$.

For characters $\chi_1,\chi_2$ of moduli at most $L^H$, put
\[
 U_1(t)=\frac{1}{M}\sum_m\alpha_m\chi_1(m)m^{\mathrm i t},
 \qquad
 U_2(t)=\frac{1}{N}\sum_k\beta_k\chi_2(k)k^{\mathrm i t}.
\]
We use Lemma~3.9(i),(ii) of K.~Matom\"aki, X.~Shao, T.~Tao and
J.~Ter\"av\"ainen, \emph{Higher uniformity of arithmetic functions in
short intervals I. All intervals} \cite{MSTT}.  We record the
ranges, in particular the dependence on the twist $v$.

First, for every fixed $C>0$,
\begin{equation}\label{eq:mult-u1}
                  \sup_{|t|\leq x^2}|U_1(t)|\ll_C L^{-C}.
\end{equation}
The identity
\[
  \mu R_Z=\mu*\mathbf 1_{\{d:\ \text{every prime divisor of }d
                                             \text{ is at most }Z\}}
\]
follows on prime powers.  For a given $d\leq\sqrt M$ in this
convolution the inner sum, apart from the factor
$\chi_1(d)d^{\mathrm i(t+v)}$, is
\[
     \sum_{\substack{M/d<k\leq2M/d\\ dk>U}}
              \mu(k)\chi_1(k)k^{\mathrm i(t+v)}.
\]
Its interval lies in $[Y,2Y]$, where $Y=M/d\geq x^{\frac{1}{12}}$.  Apply part~(ii) of the lemma with
$r=1$, large parameter $Y^{100}$ and exponent $1/100$.
It allows $|t+v|\leq2x^4$ and the stated character moduli if the
saving in that lemma is chosen larger than $H$ and $C+2$.
Partial summation removes the factor of exponent $-1/2$ in the
lemma.  The resulting bound on the inner sum is
$\ll YL^{-C-2}$, and $\sum_d1/d\leq c_Z\ll L$ over these $d$.
For larger $d$ the cost after division by $M$ is
\[
 \ll \sum_{\substack{d>\sqrt M\\p\mid d\,\Rightarrow\,p\leq Z}}
                  \frac{1}{d}
 \leq M^{-\frac{1}{2\log Z}}
          \prod_{p\leq Z}(1-p^{-1+\frac{1}{\log Z}})^{-1}.
\]
This proves \eqref{eq:mult-u1}.

Secondly, for any collection $\mathcal I$ of $x^{o(1)}$ of the
unit intervals considered above, we have
\begin{equation}\label{eq:mult-sparse}
            \sum_{I\in\mathcal I}\sup_I|U_2|^2\ll L^3.
\end{equation}
Choose a point attaining the maximum on the closure of each interval
and separate the points into three classes according to the left
endpoint modulo three.  Within a class the points are separated by at
least one.  The rows $(k^{\mathrm i t})_{N<k\leq2N}$ have Gram matrix
with entries $\sum_{N<k\leq2N} k^{\mathrm i(t-t')}$.  For
$1\leq|u|=|t-t'|\leq\sqrt N$, comparison with the integral gives
\[
    \sum_{N<k\leq2N}k^{\mathrm i u}
       \ll N/|u|+|u|\ll N/|u|.
\]
For $\sqrt N<|u|\leq x^3$, part~(i) of the lemma with the principal
character of modulus one, large parameter $x^3$, exponent $1/20$
and lower height $\sqrt N$ gives, by partial summation,
$\ll N(x^{-c}+L N^{-\frac{1}{4}})$ for some fixed $c>0$.
Here $N\geq x^{\frac{1}{6}}>(x^3)^{\frac{1}{20}}$.  The absolute row
sums are thus $O(NL)$, since there are only $x^{o(1)}$ points.
The square of the operator norm of the matrix of rows is bounded by
this quantity.  Apply it to the vector with entries
$\beta_k\chi_2(k)/N$, of squared norm $\ll L^2/N$, to obtain
\eqref{eq:mult-sparse}.

For any interval $I$ the ordinary mean value theorem also gives
\begin{equation}\label{eq:mult-mean}
 \int_I|U_1(t)U_2(t)|^2\,dt\ll L^5(1+|I|/X),
\end{equation}
since the coefficient at $n$ is $O(L\tau(n)/X)$ and $n\leq4X$.
Where $|B|\leq L^{-C_2}$ use \eqref{eq:mult-mean}.  On the
exceptional intervals use $|B|\ll1$, \eqref{eq:mult-u1} and
\eqref{eq:mult-sparse}.  The resulting bound for the integral below
is $\ll L^{5+C_1-2C_2}+L^{3-2C}$.  Thus for any fixed $C_1,C_3>0$,
on choosing $C_2,C$ sufficiently large,
\begin{equation}\label{eq:mult-majorbound}
    \int_{|t|\leq XL^{C_1}}|B(t)U_1(t)U_2(t)|^2\,dt\ll L^{-C_3}.
\end{equation}

We now apply \eqref{eq:mult-majorbound} to $Q_0$.  On an arc write
$\theta=c/q+\lambda/V$, $|\lambda|\leq2L^H$.  The six variables
$a,b,m,k,r,s$ are units modulo $q$, since $q<\mathfrak f$ and
$q<Z$.  Expand $e(c(bmk-ars-a+b)/q)$ in characters on the product
of six reduced residue groups.  Each Fourier coefficient has modulus
at most one, and their total absolute value is at most $q^6$.
The factors $e(\lambda b/V)$ and $e(-\lambda a/V)$ are absorbed in
the respective short polynomials.  With
\[
   w=\frac{bmk}{VX},\qquad w'=\frac{ars}{VX},\qquad
   \Phi(y)=\eta(y)e(\lambda y),
\]
the remaining factor is $\Phi(X(w-w'))$.

For clarity, take a smooth function $\rho$ of compact support in
$(0,\infty)$ equal to one on $[1,16]$.  Apply Fourier inversion to
\[
 (u,y)\longmapsto
 \rho(\exp u)\rho(\exp(u+y/X))
       \Phi\bigl(Xe^u(e^{\frac{y}{X}}-1)\bigr).
\]
The support is in a fixed box.  Indeed, on the support $e^u$ is
bounded away from zero and $|e^{\frac{y}{X}}-1|\ll X^{-1}$.
A derivative of total order $j$ is $O_j(L^{jH})$ there.
Substituting $u=\log w'$ and $y=X\log(w/w')$, and scaling the second
Fourier variable by $X$, gives
\[
   \Phi(X(w-w'))=
     \frac{1}{X}\int_{\mathbb R^2}
       W(t/X,s)\,w^{\mathrm i t}(w')^{\mathrm i(s-t)}\,dt\,ds,
\]
where the Fourier normalisation is included in $W$ and
\[
   |W(v,s)|\ll_j(1+|v|/L^H)^{-j}(1+|s|/L^H)^{-j}.
\]
This follows by integration by parts in each variable.  Here $s$
in the integral is a real variable, independent of the integer
summation index in $ars$.

The six sums give two products of the form $B U_1U_2$, the second
with conjugated coefficients, at $t$ and $s-t$.  Conjugation merely
changes the signs of the twists and conjugates the characters.
The normalising factor is $(VX)^2/(VX)=VX$, since
$d\theta=d\lambda/V$.  For $|t|\leq XL^{H+1}$, $|s|\leq L^{H+1}$
use Cauchy's inequality in $t$ and \eqref{eq:mult-majorbound} with
$C_1=H+2$.  In the tails, on a $t$-interval of length $T$,
Cauchy's inequality, $|B|\ll1$ and \eqref{eq:mult-mean} give
$O(L^5(1+T/X))$ uniformly in $s$.  Divide each tail into dyadic
intervals and use the displayed decay of $W$ with $j$ arbitrarily
large.  The $s,\lambda$ integrations, the number of arcs and the
character expansions cost only fixed powers of $L$.  Choosing $C_3$
and $j$ after $D,H$ gives
\begin{equation}\label{eq:mult-major}
                         Q_0\ll XVL^{-D}.
\end{equation}

\Needspace{4\baselineskip}
\medskip
\noindent\pdfbookmark[2]{The auxiliary prime factors}{argument5}\textit{The auxiliary prime factors.}
It remains to estimate $Q_1$.  Put
\[
 J=\lceil L^{\frac{1}{20}}\rceil,\qquad R=\lceil L^{\frac{2}{5}}\rceil,
 \qquad n_0=(J+1)^K,\qquad
 C_J=\prod_{i=1}^K\frac{(J+1)!}{V_i^J}.
\]
A list $G$ consists of $J+1$ distinct primes in each block, taken
without regard to order~\cite[\S\S 4, 8]{H}.  Write $P_G$ for the product of all its
primes.  We join $G$ and $G'$ if they have exactly $J$ primes in
common in each block.  On such a pair put
\[
 D_0=\prod_{p\in G\cap G'}p,\qquad
 b=\prod_{p\in G\setminus G'}p,\qquad
 a=\prod_{p\in G'\setminus G}p.
\]
We have $P_G=D_0b$, $P_{G'}=D_0a$ and $(a,b)=1$.  Conversely, for
given coprime $a,b$, a choice of $J$ further primes in each block,
avoiding $ab$, determines the two lists uniquely.  The number of
ways of omitting one prime from each block of a fixed $G$ is $n_0$.

Group the products $D_0$ into intervals $d_0\leq D_0<2d_0$ with $d_0$
a power of two.  For one such interval let
$W=[d_0VM,16d_0VM]\times[N,2N]$.  A state $(P,G)$ consists of a
primitive integer column $P=(P_1,P_2)^t$ in $W$ and a list $G$ for
which $P_G\mid P_1$.  Here primitive means $(P_1,P_2)=1$.
On joined lists belonging to the given interval define
\begin{equation}\label{eq:mult-matrix}
 \mathsf K((P,G),(Q,G'))=
 \frac{d_0}{n_0D_0}\xi(a)\xi(b)
 J_1\left(\frac{\det(P,Q)}{D_0};a,b\right).
\end{equation}
On all other pairs set the entry equal to zero.  The determinant is
divisible by $D_0$ since the two first coordinates are.  The kernel is
real and symmetric, by the symmetry of the arcs and the evenness of
$\eta$.  In this part of the proof $P,Q$ in a determinant are columns.

Take $F_0(P,G)=\alpha_{P_1/P_G}\overline{\beta_{P_2}}$,
with the previous convention on the supports.  Use the inner product
$\langle f,g\rangle_*=C_J\sum_{P,G}\overline{f(P,G)}g(P,G)$.
The two elementary bounds we require are
\begin{equation}\label{eq:mult-endpoints}
 C_J\sum_G\frac{1}{P_G}\leq\prod_{i=1}^K V_i\ll_K1,
 \qquad
 \|F_0\|_*^2\ll d_0VXL^2.
\end{equation}
In the expansion of $V_i^{J+1}$ each unordered choice of $J+1$
distinct primes occurs $(J+1)!$ times.  This proves the first bound.
For the second, count at most $16d_0VM/P_G$ positive multiples of
$P_G$ for the first coordinate and $O(N)$ choices for the second,
and use $\sup|F_0|\ll L$.

For the columns
$P=(D_0bm,s)^t$ and $Q=(D_0ar,k)^t$ we have
\[
      \frac{\det(P,Q)}{D_0}=bmk-ars,\qquad
      F_0(P,G)\overline{F_0(Q,G')}
      =\alpha_m\overline{\alpha_r}\beta_k\overline{\beta_s}.
\]
The columns lie in $W$ on the support of the summand.  The determinant
cannot vanish there, since $bmk=ars$ would imply $a\mid mk$, although
every prime dividing $a$ is at most $Z$ and $(mk,P(Z))=1$.
If a prime divided both entries of $P$, it would divide $s$ and
therefore exceed $Z$.  It would be coprime to $D_0$ and would divide
the nonzero integer $bmk-ars$ of absolute value $O(V)<Z$.  The same
argument applies to $Q$.  This proves primitivity at the two endpoints.
We retain the entries of determinant zero in the matrix when taking
powers.

By symmetry we may write the pairing with $F_0$ on the first
endpoint and its conjugate on the second.  Conversely, for such an
entry with nonzero endpoint factors, the two lists give $a,b,D_0$,
and $P_1/P_G,P_2,Q_1/P_{G'},Q_2$ recover $m,s,r,k$ respectively.  After division by $d_0$,
the weight assigned to one choice of the common primes is
\[
     \frac{C_J}{n_0D_0}
       =\prod_{i=1}^K\frac{J!}{V_i^J D_{0,i}},
       \qquad D_{0,i}=\prod_{\substack{p\mid D_0\\p\in\mathcal P_i}}p.
\]
In block $i$ make $J$ independent draws, assigning probability
$1/(pV_i)$ to $p\in\mathcal P_i$.  Summing the last display over
all the choices of common primes and all $d_0$ gives the probability
that the draws are distinct in each block and avoid the prime
divisors of $ab$.  A pair of draws in block $i$ agrees with
probability $\sum_{p\in\mathcal P_i}(pV_i)^{-2}\ll1/\mathfrak f$,
and the probability of hitting either prescribed prime in one draw
is $\ll1/\mathfrak f$.  Thus this probability is
$1+O_K((J+1)^2/\mathfrak f)$ uniformly in $a,b$.
By the absolute bound following \eqref{eq:mult-split}, for every
fixed $C>0$ we obtain
\begin{equation}\label{eq:mult-amplify}
 Q_1=\sum_{d_0}\frac{1}{d_0}\langle F_0,\mathsf K F_0\rangle_*
          +O_C(XVL^{-C}).
\end{equation}
Throughout this averaging, the coefficient of the exchanged primes
has remained $\xi(a)\xi(b)$.

\Needspace{4\baselineskip}
\medskip
\noindent\pdfbookmark[2]{Local coordinates}{argument6}\textit{Local coordinates.}
Complete a primitive column $P=(u,v)^t$ in $W$ to the unique matrix~\cite[Lemma~31]{H}
\[
       g=\begin{pmatrix}u&c\\v&d\end{pmatrix}
              \in\mathrm{SL}_2(\mathbb Z),\qquad 0\leq c<u,
\]
and put $\rho=c/u$.  To treat the possible initial columns together
we allow $u,v,\rho$ to be real, with $(u,v)^t\in W$ and
$0\leq\rho<1$, and write
\[
 g=\begin{pmatrix}u&u\rho\\v&v\rho+1/u\end{pmatrix},
 \quad \tau_\rho(z)=z_1+\rho z_2,\quad
 gz=\begin{pmatrix}u\tau_\rho(z)\\v\tau_\rho(z)+z_2/u\end{pmatrix}.
\]
When $g$ comes from an integer column this agrees with the preceding
completion.  Here and in the argument on positions the letter $z$
denotes a primitive integer vector.  Choose $w_z$ with
$\det(z,w_z)=1$.  For $\tau_\rho(z)>0$ put
\[
                  \rho_z=\frac{\tau_\rho(w_z)}{\tau_\rho(z)}
                        \pmod1 .
\]
Replacing $w_z$ by $w_z+hz$ changes the quotient by $h$.  In the
integer case $\rho_z$ is the parameter of the column $gz$, since
$gw_z$ completes that column.  When using the quotient as a real
number below, we take the value for the chosen $w_z$.

The positions are the primitive $z$ for which $gz\in W$ and
$|z|\leq C R d_0V$, with $C$ a sufficiently large fixed constant.
This last restriction omits no path of length at most $2R$ starting
at $e_1=(1,0)^t$.  Indeed, $1/16\leq\tau_\rho(z)\leq16$ and
\begin{equation}\label{eq:mult-displacement}
 \frac{z'_2}{\tau_\rho(z')}-\frac{z_2}{\tau_\rho(z)}
      =\frac{\det(z,z')}{\tau_\rho(z)\tau_\rho(z')}.
\end{equation}
Along an edge the determinant is $O(d_0V)$, by the support of $\eta$.
Summation along the path bounds $|z_2|$ and then $|z_1|$ by
$O(Rd_0V)$.  For any two positions the quotient
$\tau_\rho(z')/\tau_\rho(z)$ lies in $[1/16,16]$, since it is the
quotient of their first coordinates after applying $g$.  Thus, for
fixed $z$ and integer $j$, there are at most $16$ positions $z'$ with
$\det(z,z')=j$.  In fact $z'=hz+jw_z$ and
$h+j\rho_z\in[1/16,16]$.

\Needspace{4\baselineskip}
\medskip
\noindent\pdfbookmark[2]{Two spacing conditions}{argument7}\textit{Two spacing conditions.}
Call a product obtained by omitting one prime in each block of $G$
an omission product.  For a state $(z,G)$ we impose the following
two conditions at $\rho_z$~\cite[\S 4]{H}.  For a state $(P,G)$ in the arithmetic
matrix we impose them at $c/u$.  The norm $\|\cdot\|_{\mathbb T}$
is distance to the nearest integer.

\smallskip
\noindent (i) For every omission product $D_0\in[d_0,2d_0)$,
\begin{equation}\label{eq:mult-test1}
       \|\ell D_0\rho_z\|_{\mathbb T}>V^{-\frac{7}{10}}
                   \qquad(1\leq\ell\leq V^{\frac{1}{5}}).
\end{equation}

\noindent (ii) Let $I\subseteq\{1,\ldots,K\}$ be nonempty and
$i_*=\max I$.  Draw one prime in each block outside $I$ independently
with the probabilities $1/(pV_i)$ and denote their product by $T'$.
Except on draws of probability at most $\exp(-w_{i_*}/4)$, we require
\begin{equation}\label{eq:mult-test2}
 \|(D_0U'-D'_0U'')T'\rho_z\|_{\mathbb T}
       \geq100e^{-w_{i_*}}\qquad (D_0U'\ne D'_0U'')
\end{equation}
simultaneously for all omission products $D_0,D'_0$ and all
$U',U''$ obtained by taking one prime from each block in
$I\setminus\{i_*\}$.  Empty products are one.  We require (ii) for
every such $I$.

\smallskip
Call a state good when it satisfies both conditions.  For fixed $G$
the measure of the parameters in $[0,1)$ at which a condition fails
is $O_K(\mathfrak f^{-\frac{1}{3}})$.  To see this, multiplication by a
nonzero integer preserves uniform measure on $\mathbb T$.  Hence the
exceptional measure for (i) is $\ll n_0V^{-\frac{1}{2}}$.  For (ii) the
number of possible $D_0U'$ is at most
\[
      n_0\exp\left(2\sum_{i<i_*}w_i\right)\leq\exp(w_{i_*}/6),
\]
since $\sum_{i<i_*}w_i\leq w_{i_*}/15$ and
$\log n_0=O_K(\log L)=o(w_1)$.  For each fixed $T'$ a union bound
over pairs gives exceptional measure at most
$200\exp(-2w_{i_*}/3)$.  Average over $T'$ and apply Markov's
inequality at $\exp(-w_{i_*}/4)$.  The measure lost for this $I$
is at most $200\exp(-5w_{i_*}/12)$.  Summing over $I$ proves the
assertion.

We record a consequence of (i).  For a prime $p$, write $[z]_p$ for
the line spanned by the reduction of $z$ in $\mathbb F_p^2$, which
is nonzero by primitivity.  Fix a good state $(z_*,G)$ admitting
$D_0$ in the given interval.  Consider positions $z$ for which
$[z]_p=[z_*]_p$ at every $p\mid D_0$ and
$|\det(z_*,z)|\ll d_0V$.  Since $D_0$ is squarefree, the first
condition is equivalent to $D_0\mid\det(z_*,z)$.  We may thus write
$z=hz_*+\ell D_0w_{z_*}$, and both coordinates of
\[
                  \left(\frac{\ell}{V},
                         h+\ell D_0\rho_{z_*}\right)
\]
are bounded.  These pairs form a lattice of covolume $V^{-1}$ when
$h,\ell$ run over the integers.  Its shortest nonzero length
$\lambda$ is $\gg V^{-\frac{4}{5}}$.  For $|\ell|>V^{\frac{1}{5}}$ use
the first coordinate, for $0<|\ell|\leq V^{\frac{1}{5}}$ use
\eqref{eq:mult-test1}, and for $\ell=0$ use $|h|\geq1$.
Minkowski's theorem gives $\lambda\ll V^{-\frac{1}{2}}$.

Choose a shortest vector and complete it to a basis, reducing the
projection of the second vector on the first to length at most
$\lambda/2$.  Its perpendicular component has length $1/(V\lambda)$.
A vector of bounded length consequently has second coefficient
$O(V\lambda)$ and first coefficient $O(\lambda^{-1}+V\lambda)
=O(\lambda^{-1})$.  Pulling the basis back to the lattice generated
by $z_*,D_0w_{z_*}$ and choosing its orientation, we obtain
\begin{equation}\label{eq:mult-lattice}
 \begin{gathered}
 z=B_0 k,\qquad \det B_0=D_0,\qquad |k_1|\leq A',\quad |k_2|\leq B',\\
 A'\asymp\lambda^{-1},\quad B'\asymp V\lambda,\quad
 A'B'\asymp V,\qquad V^{\frac{1}{10}}\leq A',B'\leq V^{\frac{9}{10}}.
 \end{gathered}
\end{equation}
Here $B_0$ is an integer matrix.  The two bounds with exponent
$1/10$ and $9/10$ allow for the fixed constants in the box.

\Needspace{4\baselineskip}
\medskip
\noindent\pdfbookmark[2]{Conditional expectations}{argument8}\textit{Conditional expectations.}
Fix the real parameters $u,v,\rho$.  For each prime $p$ in the
selected blocks choose a line $\omega_p$ independently and uniformly
from $\mathbb P^1(\mathbb F_p)$.  For $s=(z,G)$ the event
\[
 C_s=\{\omega_p=[z]_p\text{ for every }p\in G\}
 \quad\text{has probability}\quad
 \pi_G=\prod_{p\in G}\frac{1}{p+1}.
\]
We use the same convention for $\pi$ on any subset of primes, or on
their squarefree product.  Use \eqref{eq:mult-matrix} on positions
$z,z'$ in place of the columns $P,Q$, with the extra requirement
$D_0\mid\det(z,z')$.  Set the entry equal to zero if either state is
bad.  Write $\mathsf K(s,t)$ for these deterministic entries in the
present calculation, and put
\[
         A_\omega(s,t)=\mathbf 1_{C_s}\mathsf K(s,t)\mathbf 1_{C_t}.
\]
The divisibility condition ensures that the two lines agree at every
prime in $G\cap G'$ whenever the entry is nonzero.

A vector supported on the allowed states has entries
$\mathbf 1_{C_s}f_s(\omega_{p\notin G})$.  Its squared norm,
averaged over the lines, is
\[
              \|f\|^2=\sum_{s=(z,G)}\pi_G\mathbb E|f_s|^2.
\]
Write $\mathbb E_p$ for averaging in the single coordinate
$\omega_p$.  The operators $\mathbb E_p$ are commuting orthogonal
projections.  Multiplying out
$\prod_{p\notin G}(\mathbb E_p+(1-\mathbb E_p))$ gives
\begin{equation}\label{eq:mult-orthogonal}
  f_s=\sum_{S\cap G=\varnothing}f_{s,S},\qquad
  \mathbb E|f_s|^2=\sum_{S\cap G=\varnothing}\mathbb E|f_{s,S}|^2 .
\end{equation}
The component indexed by $S$ depends only on coordinates in $S$
and has mean zero separately in each of them~\cite[\S 5]{H}.  Two distinct components
are orthogonal by averaging over a prime in their symmetric difference.

We say the vector has degree at most $B_*$ if every component with
$|S|>B_*$ vanishes.  From a state $t=(z',G')$ to $s=(z,G)$, the
coordinates of $G\setminus G'$ in $f_t$ are fixed on $C_s$.
The only new factors in the free coordinates at $s$ are the $K$
indicators at the primes of $G'\setminus G$.  Consequently applying
$A_\omega$ increases the degree by at most $K$.  Put $B_*=KR$.

We shall show that for any prescribed $G_*>0$, if $H$ and then $K$
are sufficiently large,
\begin{equation}\label{eq:mult-energy}
      \left|\mathbb E\langle f,A_\omega f\rangle\right|
                \leq L^{-G_*}\|f\|^2
       \qquad(\text{degree at most }B_*).
\end{equation}
Here the inner product inside the expectation is the ordinary sum
over states, with the indicators $\mathbf 1_{C_s}$ included in the
entries of the vector.

On an edge $s=(z,G)$, $t=(z',G')$, use $a,b$ also for the sets of
prime divisors of $a,b$, respectively.  Thus $a=G'\setminus G$ and
$b=G\setminus G'$.  Since each shared coordinate has a single
prescribed value, independence gives
\begin{equation}\label{eq:mult-pair}
\begin{aligned}
 &\mathbb E\left[\mathbf 1_{C_s}\mathbf 1_{C_t}
                         \overline{f_s}f_t\right]\\
 &\qquad=\pi_{G\cup G'}\mathbb E_{\mathrm{rest}}
 \left[\overline{f_s(\omega_a=[z']_a)}\,f_t(\omega_b=[z]_b)\right].
\end{aligned}
\end{equation}
The remaining average is over the coordinates outside $G\cup G'$.
In particular, the factor in front is $\pi_G\pi_a=\pi_{G'}\pi_b$.
The events $C_s,C_t$ themselves need not be independent.

On this edge write
\[
   f_s^0=\mathbb E_a f_s,\quad f_s^1=f_s-f_s^0,\qquad
   f_t^0=\mathbb E_b f_t,\quad f_t^1=f_t-f_t^0,
\]
where the subscript on an expectation denotes all coordinates in the
indicated set.  We first estimate the term with the two averages.

\Needspace{4\baselineskip}
\medskip
\noindent\pdfbookmark[2]{The two averages}{argument9}\textit{The two averages.}
In \eqref{eq:mult-orthogonal} the average over $a$ keeps precisely
those components for which $S\cap(G\cup G')=\varnothing$, and the
same holds for the other endpoint.  Orthogonality in
\eqref{eq:mult-pair} forces the two surviving sets $S$ to be equal.
For each fixed $S$, multiply the component at $s$ by $\sqrt{\pi_G}$.
Since $\pi_{G\cup G'}/\sqrt{\pi_G\pi_{G'}}=\sqrt{\pi_a\pi_b}$,
we must bound the scalar matrix with entries
\[
                  \mathsf K(s,t)\sqrt{\pi_a\pi_b}
\]
on lists avoiding $S$.  We may apply the scalar bound for each choice
of the coordinates in $S$ and then integrate.

Group the entries according to the actual common set $G\cap G'$.
For a fixed common set the row is indexed by $(z,b)$ and the column
by $(z',a)$.  Thus $\xi(b)$ multiplies the row and $\xi(a)$ the
column.  Multiplication on either side by the corresponding diagonal
matrix has norm at most one.  This is where we use that $\xi$ is a
function of the exchanged product alone.  No factorisation of $\xi$
over its prime divisors is required.

Suppose the norm for each common set, with $1/n_0$ removed, is at
most $\delta$.  For any two vectors the contribution from this set
is at most $\delta/n_0$ times the product of their norms restricted
to its rows and columns.  Each state occurs in at most $n_0$ such
restrictions, one for each omission.  Cauchy's inequality over the
common sets therefore bounds the full norm by $\delta$.

In estimating one such matrix, first allow an exchanged prime in the
row to coincide with one in the column.  This is an extension of the
formula with the common set kept fixed.  The entries added have norm
$\ll_K(1+L^{3H})/\mathfrak f$.  In fact, use Schur's test with
weights $\sqrt{\pi_b}$ on rows and $\sqrt{\pi_a}$ on columns.
For fixed $b$ the sum of $\pi_a$ over the choices with a coincidence
is bounded by
\[
    \sum_{p\mid b}\frac{1}{p+1}
       \prod_{\substack{1\leq i\leq K\\p\notin\mathcal P_i}} V_i
    \ll_K \mathfrak f^{-1}.
\]
For each $a$ the exact equation gives at most $16$ positions $z'$.
For the comparison term there are $O(V)$ possible values of
$\det(z,z')/D_0$, each giving at most $16$ positions, with weight
$O(L^{3H}/V)$.  This proves the row estimate and the column estimate
is identical.  We may therefore restore the disjointness of $a,b$
at the stated cost.

Partition the positions according to their lines at the primes
dividing $D_0$ and according to intervals of length $d_0V$ in
$z_2/\tau_\rho(z)$.  Only equal systems of lines can interact.
By \eqref{eq:mult-displacement} each interval meets only a bounded
number of others through the kernel.  For two such intervals with a
nonzero entry, choose a good position in that entry as $z_*$.
Every position under consideration has determinant $O(d_0V)$ with
$z_*$ by \eqref{eq:mult-displacement}.  Thus \eqref{eq:mult-lattice}
applies with a single basis on the two intervals.  In that basis
$\det(B_0k,B_0l)/D_0=\det(k,l)$.  The bounded overlap of the
intervals costs only a constant by Cauchy's inequality.

The factors $\sqrt{V\pi_b}$ and $\sqrt{V\pi_a}$ are bounded, since
$\pi_a\leq1/a$, $\pi_b\leq1/b$ and $a,b\geq V$.  Absorb them,
$\xi(a),\xi(b)$ and the restrictions on the individual endpoints
into the two vectors.  After extending the vectors by zero, we need
only bound the matrix
\begin{equation}\label{eq:mult-fourier}
    \frac{1}{V}\eta\left(\frac{\det(k,l)}V\right)
     \int_{\mathbb T\setminus\mathfrak M}
        e\bigl(\theta(\det(k,l)-a+b)\bigr)\,d\theta
\end{equation}
on the box in \eqref{eq:mult-lattice} times $\mathbb Z$.
Here we have also used $d_0/D_0\leq1$.  This extension uses only
restrictions on rows and columns after the preceding estimate for
coincidences.

Indeed, for fixed $k,l$ the expression in \eqref{eq:mult-fourier}
depends on $a,b$ through $b-a$.  Fourier transformation in the
integer coordinate, with convention $\sum_a f(a)e(-a\theta)$,
and Parseval's identity reduce the norm to the supremum over
$\theta\notin\mathfrak M$ of the norm of
\[
  \left(\frac{1}{V}\eta(\det(k,l)/V)e(\theta\det(k,l))\right)_{k,l}.
\]
By Fourier inversion of $\eta$ this is an integral of matrices with
phase $\theta'=\theta+v/V$.  The part $|v|>L^H/2$ costs
$O_C(L^{-C})$ for every $C$, since the box has $O(V)$ points and
the Fourier transform of $\eta$ decreases rapidly.

For $|v|\leq L^H/2$, Dirichlet approximation furnishes a reduced
fraction $c/q$ with
\[
 L^H<q\leq\lceil V/L^H\rceil,\qquad
 |\theta'-c/q|\leq\frac{1}{q\lceil V/L^H\rceil}\leq\frac{1}{q^2}.
\]
If $q\leq L^H$, the triangle inequality would give
$\|\theta-c/q\|_{\mathbb T}\leq 3L^H/(2V)$, contrary to the
choice of $\theta$.  Since
\[
 e(\theta'\det(k,l))=e(\theta'k_1l_2)e(-\theta'k_2l_1),
\]
the norm of this matrix, before division by $V$, is the square of
the norm of $(e(\theta'ij))_{|i|\leq A',\,|j|\leq B'}$~\cite[Lemma~26]{H}.  This follows
by interchanging the column coordinates and applying the rectangular
matrix and its adjoint in the two separate coordinates.  The absolute
row sums of its product with its adjoint are
\[
 \ll\sum_{|h|\leq2A'}\min(B',\|h\theta'\|_{\mathbb T}^{-1})
 \ll (A'/q+1)(B'+q\log(2q)).
\]
The summand at $h=0$ is interpreted as $B'$.  For the last bound,
divide the $h$ into intervals of length $\lfloor q/2\rfloor$.
Within each the points $h\theta'$ are separated by at least $1/(2q)$
modulo one.  Retaining the nearest point to zero and summing the
reciprocals of the other distances proves the assertion.

Dividing by $V$, the four terms are
$\ll 1/q+\log(2q)/B'+1/A'+q\log(2q)/V$.
Since $\log(2V)\ll_K L^{\frac{1}{4}}$, we may take
\begin{equation}\label{eq:mult-av}
 \delta\ll_K L^{\frac{1}{4}-H}
       +V^{-\frac{1}{10}}\log(2V)+(1+L^{3H})/\mathfrak f .
\end{equation}
Summation over $S$ by \eqref{eq:mult-orthogonal} now gives
$\delta\|f\|^2$ for the contribution of the two averages.

\Needspace{4\baselineskip}
\medskip
\noindent\pdfbookmark[2]{The terms containing a difference}{argument10}\textit{The terms containing a difference.}
For $j=0,1$ sum over directed edges and put
\[
 \mathcal E_j=\sum_{s,t}|\mathsf K(s,t)|\,\pi_{G\cup G'}
   \mathbb E_{\mathrm{rest}}\bigl|f_s^j(\omega_a=[z']_a)\bigr|^2.
\]
As $f_s^0$ is independent of the lines in $a$, its squared mean is
at most $\mathbb E|f_s|^2$.  For each omission and fixed $a$, the
position count used in Schur's test costs $O(1+L^{3H})$.
Since $\pi_{G\cup G'}=\pi_G\pi_a$,
$\sum_a\pi_a\leq\prod_iV_i\ll_K1$ and the $n_0$ omissions carry
weight $1/n_0$, we get
\begin{equation}\label{eq:mult-e0}
                  \mathcal E_0\ll_K L^{3H}\|f\|^2.
\end{equation}
We next prove
\begin{equation}\label{eq:mult-e1}
 \mathcal E_1\ll_K
 \left(\frac{B_*}{n_0}+B_*^K\mathfrak f^{-\frac{1}{4}}
    +B_*^KL^{3H}(\mathfrak f^{-1}+V^{-\frac{1}{10}})\right)\|f\|^2.
\end{equation}

By \eqref{eq:mult-orthogonal},
$f_s^1=\sum_{S:\,S\cap a\ne\varnothing}f_{s,S}$.  After the lines
in $a$ have been fixed, components with distinct $S\setminus a$
are still orthogonal in the remaining variables.  For a given
$S\setminus a$ there are at most $2^K$ choices for $S\cap a$.
Applying Cauchy's inequality only within each such group gives
\begin{align*}
 &\mathbb E_{\mathrm{rest}}
       |f_s^1(\omega_a=[z']_a)|^2\\
 &\quad\leq 2^K\sum_{S:\,S\cap a\ne\varnothing}
       \mathbb E_{\mathrm{rest}}
       |f_{s,S}(\omega_{S\cap a}=[z']_{S\cap a})|^2.
\end{align*}
For $I'=S\cap a$ we have the exact identity
\begin{equation}\label{eq:mult-conditioning}
\begin{aligned}
 &\pi_a\mathbb E_{\mathrm{rest}}
    |f_{s,S}(\omega_{I'}=[z']_{I'})|^2\\
 &\qquad=\pi_{a\setminus I'}\,
        \mathbb E\left[|f_{s,S}|^2
                     \prod_{p\in I'}\mathbf 1_{\omega_p=[z']_p}\right].
\end{aligned}
\end{equation}
In fact the product of indicators has mean $\pi_{I'}$.
Conditional on this event, the coordinates in $S\setminus a$
retain their original distribution.  Multiplying the conditional
mean by $\pi_{a\setminus I'}\pi_{I'}=\pi_a$ gives the left hand side.

Fix $s,S$ and a value for every line in $S$.  In view of
\eqref{eq:mult-conditioning} it suffices to count the possible edges
with these values fixed, before averaging against $|f_{s,S}|^2$~\cite[\S 7]{H}.
Write $a_i$ for the prime of $a$ in $\mathcal P_i$, and let $I$
be the nonempty set of indices for which $a_i\in S$.  The primes
outside $I$ have masses $1/(a_i+1)$, whereas those in $I$ have
unit mass and are required to satisfy $[z']_{a_i}=\omega_{a_i}$.
The product of the former masses is at most a constant depending
on $K$ times the probability of drawing the same primes in (ii).
We average over the $n_0$ omissions from $G$.  We may bound
$d_0/D_0$ and the coefficients by one.

For the exact equation put $i_*=\max I$, $p=a_{i_*}$,
$U'=\prod_{i\in I\setminus\{i_*\}}a_i$ and
$T'=\prod_{i\notin I}a_i$.  Then $a=pU'T'$ and
\[
 j=\det(z,z')=D_0(a-b)=D_0pU'T'-P_G
                  \equiv-P_G\not\equiv0\pmod p ,
\]
because $p\in S$ and $S\cap G=\varnothing$.
In the basis $(z,w_z)$ write $z'=hz+jw_z$.  Modulo $p$, the line
of $(h,j)^t$ either cannot be the prescribed line or determines a
unique class $h\equiv h_*\pmod p$.  Indeed, $j$ is fixed and nonzero
modulo $p$, and the line then determines $h/j$.  In particular $h_*$
does not depend on $D_0$ or $U'$.

Using the unreduced value of $\rho_z$ in $|h+j\rho_z|\leq16$,
substitute $h\equiv h_*\pmod p$ and divide by $p$.  We obtain
\begin{equation}\label{eq:mult-unique}
 \left\|D_0U'T'\rho_z+\frac{h_*-P_G\rho_z}{p}
                                      \right\|_{\mathbb T}
      \leq\frac{16}{p}.
\end{equation}
For a nonexceptional draw of $T'$, two distinct products $D_0U'$
satisfying \eqref{eq:mult-unique} for the same $p$ would give
\[
    \|(D_0U'-D'_0U'')T'\rho_z\|_{\mathbb T}
       \leq32/p<100e^{-w_{i_*}},
\]
contrary to \eqref{eq:mult-test2}.  Thus at most one such product
is possible.  Its factors in $G$ recover $D_0$, since the factors
of $U'$ belong to $S$ and $S\cap G=\varnothing$.  This recovers the
omission from $G$ and each prime of $U'$ as well.  There are at most
$|S|\leq B_*$ choices of $p$ and at most $16$ positions for the
resulting determinant.  The contribution after averaging over the
omissions is therefore $\ll_K B_*/n_0$.

On exceptional draws there are at most $B_*^K$ choices of the primes
in $I$ for each omission.  Their contribution is
$\ll_K B_*^K\exp(-w_{i_*}/4)\ll_K B_*^K\mathfrak f^{-\frac{1}{4}}$.
This deals with the exact part of $J_1$.

For the comparison part, fix the omission and exchanged primes.
Apply \eqref{eq:mult-lattice} with $z_*=z$ to the possible $z'$.
As $p\nmid D_0=\det B_0$, the requirement $[z']_p=\omega_p$
imposes a nontrivial linear congruence modulo $p$ in the two box
coordinates.  Fixing one coordinate and solving for the other bounds
the number of possibilities by
\[
  \ll A'B'/p+\max(A',B')
       \ll V(\mathfrak f^{-1}+V^{-\frac{1}{10}}).
\]
Multiplication by $|J_0|\ll L^{3H}/V$ and summation over the at most
$B_*^K$ choices in $I$ give the last term in \eqref{eq:mult-e1}.
The masses of all draws outside $I$ have bounded sum, and the
normalisation $1/n_0$ pays for the choices of the omission.
The sum over $I$ costs at most $2^K$.  These bounds hold for every
assignment of the lines in $S$.  Integrating in \eqref{eq:mult-conditioning}
and summing $\pi_G\mathbb E|f_{s,S}|^2$ over $s,S$ proves
\eqref{eq:mult-e1}.

By symmetry the estimates for the other endpoint are the same.
Cauchy's inequality in \eqref{eq:mult-pair} bounds the total of the
three terms containing a difference, in absolute value, by
$2\sqrt{\mathcal E_0\mathcal E_1}+\mathcal E_1$.  Since
$B_*=KR\ll_K L^{\frac{2}{5}}$ and $n_0\geq L^{\frac{K}{20}}$, we see
from \eqref{eq:mult-av}, \eqref{eq:mult-e0} and \eqref{eq:mult-e1}
that, for $K\geq8$ and any fixed $C>0$,
\[
 \left|\mathbb E\langle f,A_\omega f\rangle\right|
 \ll_{K,H,C}
 \left(L^{\frac{1}{4}-H}+L^{\frac{3H}{2}+\frac{1}{5}-\frac{K}{40}}
                        +L^{-C}\right)\|f\|^2.
\]
All terms containing a fixed negative power of $\mathfrak f$ or $V$
have been absorbed in $L^{-C}$.  Choose
\begin{equation}\label{eq:mult-parameters}
       H>G_*+3,\qquad K_0>40\left(G_*+\frac{3H}{2}+3\right).
\end{equation}
This proves \eqref{eq:mult-energy} for all sufficiently large $x$
and every fixed $K\geq K_0$.

On the Hilbert space with the averaged norm, the map
$f(\omega)\mapsto A_\omega f(\omega)$ is self-adjoint.  Its
compression to degree at most $KR$ therefore has operator norm
at most $L^{-G_*}$ by \eqref{eq:mult-energy}.  Start with the vector
whose only nonzero entry is $\mathbf 1_{C_s}$ at $s$.  It has degree
zero in the free variables and squared norm $\pi_G$.  After $j\leq R$
applications the degree is at most $jK$, so the projections in the
compressed operator leave every intermediate vector unchanged.
Taking the squared norm after $R$ applications yields
\begin{equation}\label{eq:mult-diag}
     \mathbb E\big[(A_\omega^{2R})_{s,s}\big]
                    \leq\pi_G L^{-2RG_*}.
\end{equation}
The indicator $\mathbf 1_{C_s}$ may be omitted in this diagonal
entry since the row at $s$ vanishes off $C_s$.

\Needspace{4\baselineskip}
\medskip
\noindent\pdfbookmark[2]{The return to integer columns}{argument11}\textit{The return to integer columns.}
Let $\mathsf K$ again denote the arithmetic matrix
\eqref{eq:mult-matrix} and let $A_{\mathrm{ar}}$ be obtained by setting
its entries equal to zero whenever either endpoint fails one of
the spacing conditions.  We shall show
\begin{align}
 C_J\operatorname{tr}(A_{\mathrm{ar}}^{2R})
   &\ll d_0VX L^{-2RG_*},\label{eq:mult-trace}\\
 C_J\sum_{s,t}|(\mathsf K-A_{\mathrm{ar}})(s,t)|
   &\ll_C d_0VX L^{-C}\qquad(C>0).\label{eq:mult-bad}
\end{align}
We give the details of the comparison since a prime may occur in
several lists along a path.

Put $U_0=d_0VM$.  For a squarefree integer $S_0$, prescribe one line
in $\mathbb F_p^2$ for each $p\mid S_0$.  Count the primitive columns
$P=(u,v)^t$ with completion $g$ as above, for which
$(u/U_0,v/N,c/u)\in I_1\times I_2\times I_3$ and the kernel of the
row $(u,c)$ modulo $p$ is the prescribed line for every $p\mid S_0$.
For intervals $I_1,I_2\subseteq[1,16]$ and $I_3\subseteq[0,1)$
the count is
\begin{equation}\label{eq:mult-root}
 \frac{U_0N}{\zeta(2)}|I_1||I_2||I_3|\prod_{p\mid S_0}\frac{1}{p+1}
 +O\left(U_0NS_0^4\min(U_0,N)^{-\frac{1}{100}}\right).
\end{equation}
Indeed, Lemma~A.1 of L\"u, Wang and Wu \cite{LWW} applies
to a prescribed class of $g$ in
$\mathrm{SL}_2(\mathbb Z/S_0\mathbb Z)$, with the two scales there
equal to $U_0,N\geq2$.  It gives the density
$1/|\mathrm{SL}_2(\mathbb Z/S_0\mathbb Z)|$ among primitive columns,
with error $O(U_0NS_0^2\min(U_0,N)^{-\frac{1}{100}})$ for each class.
A prescribed kernel modulo $p$ allows $p-1$ nonzero first rows and
$p$ completions for each.  The proportion is therefore
$p(p-1)/(p(p^2-1))=1/(p+1)$.  There are at most $S_0^2$ allowed
classes in total.  The Chinese remainder theorem gives
\eqref{eq:mult-root}, including its error term.

Expand the trace in \eqref{eq:mult-trace} into closed walks of length
$2R$.  For each walk take the completion $g$ of the initial column
$P$ and write its successive columns as $P_j=gz_j$.  Then
$z_0=z_{2R}=e_1$ and all positions are primitive.  The determinant
is unchanged.  For every prime in the list $G_j$ we have
\begin{equation}\label{eq:mult-line}
 p\mid(P_j)_1
 \quad\Longleftrightarrow\quad
 u(z_j)_1+c(z_j)_2\equiv0\pmod p
 \quad\Longleftrightarrow\quad
 [z_j]_p=\ker(u,c)\pmod p .
\end{equation}
Here $\ker(u,c)$ denotes the kernel of the nonzero row over
$\mathbb F_p$.  If two occurrences of a prime prescribe different
lines the walk contributes zero, both for the integer columns and
for the random lines.  Otherwise take $S_0$ to be the product of
the distinct primes in all the lists.  Its factor in
\eqref{eq:mult-root} is exactly the probability of the simultaneous
events $C_{(z_j,G_j)}$.  In particular, a prime that reappears after
several steps still contributes just one factor $1/(p+1)$.

For fixed positions and lists, the weight of the walk before imposing
the restrictions on the real parameters is the product of the entries
in \eqref{eq:mult-matrix}, with $z_j$ in place of $P_j$.  It is
independent of the initial column.  It remains to apply
\eqref{eq:mult-root} on the region where all $gz_j\in W$ and all
states are good.  We verify that the accumulated error is admissible.

First,
\[
 \log(d_0V)\ll_K (J+1)L^{\frac{1}{4}}\ll_K L^{\frac{3}{10}},\qquad
 \log S_0\ll_K(J+2R+1)L^{\frac{1}{4}}=o(L).
\]
For the latter bound use that at most $K$ new primes enter at any
step.  By \eqref{eq:mult-displacement} there are $O((Rd_0V)^2)$
possible positions at each step.  There are at most
$\exp(O_K((J+1)L^{\frac{1}{4}}))$ choices of a list, even if the
overlap requirement is ignored.  Also
$\log C_J=O_K((J+1)\log(J+1))$ and each entry is bounded.
Consequently the sum of the absolute weights of all the position
and list sequences, multiplied by $C_J$, is at most
\[
 \exp\left(O_K\left(
   R\big((J+1)L^{\frac{1}{4}}+\log R\big)
       +(J+1)\log(J+1)\right)\right)=x^{o(1)} .
\]

Use the coordinates $(s,t,\rho)=(u/U_0,v/N,c/u)$ in
$[1,16]\times[1,2]\times[0,1)$ and subdivide this box into cubes
of side comparable to $x^{-\frac{1}{3600}}$.  We may first impose
$1/16\leq\tau_\rho(z_j)\leq16$ at each position.  The other
boundaries coming from $gz_j\in W$ are
\[
    s\tau_\rho(z_j)\in\{1,16\},\qquad
    t\tau_\rho(z_j)+\frac{(z_j)_2}{U_0Ns}\in\{1,2\}.
\]
Solving the first for $s$ and the second for $t$ gives graphs with
Lipschitz constants $x^{o(1)}$, since $|z_j|\ll Rd_0V=x^{o(1)}$
and $\tau_\rho(z_j)$ is bounded away from zero.
For the spacing conditions the unreduced parameter has derivative
\[
 \frac{d}{d\rho}
 \frac{\tau_\rho(w_{z_j})}{\tau_\rho(z_j)}
       =\frac{\det(z_j,w_{z_j})}{\tau_\rho(z_j)^2}
       =\frac{1}{\tau_\rho(z_j)^2}.
\]
On the indicated range it is monotone with bounded variation.
Each threshold in \eqref{eq:mult-test1} or \eqref{eq:mult-test2}
is therefore crossed at most $x^{o(1)}$ times, since the integer
multiplying the parameter has size $x^{o(1)}$.  There are only
$x^{o(1)}$ such integers and choices of the primes, including every
possible draw of $T'$ in (ii).  The probability of the exceptional
draws can change only at one of these crossings.  Thus all the tests
together contribute $x^{o(1)}$ more boundary planes.

It follows that the cubes meeting the boundary have total volume
$x^{-\frac{1}{3600}+o(1)}$.  Apply \eqref{eq:mult-root} to the interior
cubes and bound the boundary cubes by the same formula.  There are
$O(x^{\frac{1}{1200}})$ cubes in all.  Since $\min(U_0,N)\geq x^{\frac{1}{6}}$
and $S_0=x^{o(1)}$, the error from one cube divided by $U_0N$ is
$\ll x^{-\frac{1}{600}+o(1)}$.  The total error for any fixed walk
is therefore $O(U_0N x^{-\frac{1}{4000}})$, including the boundary.
The sum over all walks still saves a fixed power of $x$.

Expanding the random matrix power in the same order, we have proved
\begin{align*}
 C_J\operatorname{tr}(A_{\mathrm{ar}}^{2R})
   &=
 \frac{U_0N}{\zeta(2)}
 \int_1^{16}\!\int_1^2\!\int_0^1
 C_J\sum_G\mathbb E
   \big[(A_\omega^{2R})_{(e_1,G),(e_1,G)}\big]\,
                 d\rho\,dt\,ds\\
   &\quad+O(U_0N x^{-\frac{1}{5000}}).
\end{align*}
The matrix in the integrand is formed with $u=U_0s$, $v=Nt$.
By \eqref{eq:mult-diag} and \eqref{eq:mult-endpoints}, since
$\pi_G\leq P_G^{-1}$, the integrand is $\ll_K L^{-2RG_*}$.
Now $U_0N=d_0VX$ and $R\log L=o(L)$, proving
\eqref{eq:mult-trace}.

For \eqref{eq:mult-bad} use the same comparison on a single
directed edge with absolute weight and initial state bad.  The
initial parameter is $\rho$ itself, since $z_0=e_1$.  For each $G$
the measure of such parameters is $\ll_K\mathfrak f^{-\frac{1}{3}}$.
The factor for the lines is $\pi_G\pi_a$.  The $n_0$ possible
omissions have weight $1/n_0$, the sum of $\pi_a$ is bounded, and
the sum over the terminal positions costs $O(1+L^{3H})$ as in
\eqref{eq:mult-e0}.  Multiplying by $C_J$, summing over $G$ and
using symmetry for the other endpoint bounds the left hand side
of \eqref{eq:mult-bad} by
\[
       \ll_K d_0VX\left((1+L^{3H})\mathfrak f^{-\frac{1}{3}}
                                      +x^{-\frac{1}{5000}}\right).
\]
This proves \eqref{eq:mult-bad}.

\Needspace{4\baselineskip}
\medskip
\noindent\pdfbookmark[2]{From the trace to the original sum}{argument12}\textit{From the trace to the original sum.}
Let $\mathcal D$ be the largest number of nonzero entries in a row
of $A_{\mathrm{ar}}^R$.  Fix the initial column of that row.
Every possible terminal column is $gz$ with $|z|\ll Rd_0V$,
by \eqref{eq:mult-displacement}.  For a given column the first
coordinate has $O(L)$ distinct prime divisors, and a list consists
of $K(J+1)$ of them.  It follows that
\[
       \mathcal D\ll (Rd_0V)^2 L^{O_K(J+1)},\qquad
       \log(2+\mathcal D)\ll_K L^{\frac{3}{10}}=o(R).
\]
Using Cauchy's inequality in each row, followed by symmetry, we get
\begin{align*}
 \|A_{\mathrm{ar}}^R F_0\|_*^2
  &\leq C_J\mathcal D\|F_0\|_\infty^2
                   \sum_{s,t}|(A_{\mathrm{ar}}^R)_{s,t}|^2\\
  &=C_J\mathcal D\|F_0\|_\infty^2
                   \operatorname{tr}(A_{\mathrm{ar}}^{2R}).
\end{align*}
In an orthonormal eigenbasis for $A_{\mathrm{ar}}$, apply H\"older's
inequality with exponents $2R$ and $2R/(2R-1)$ to the absolute
eigenvalues, weighted by the squared coefficients of $F_0$.
This gives
\[
 |\langle F_0,A_{\mathrm{ar}}F_0\rangle_*|
       \leq \|F_0\|_*^{2-\frac{1}{R}}
                  \|A_{\mathrm{ar}}^RF_0\|_*^{\frac{1}{R}}.
\]
By \eqref{eq:mult-endpoints}, \eqref{eq:mult-trace} and
$\|F_0\|_\infty\ll L$, the last expression is
\[
 \ll (d_0VXL^2)^{1-\frac{1}{2R}}
       \left(\mathcal D\,d_0VXL^2 L^{-2RG_*}\right)^{\frac{1}{2R}}
 \ll d_0VXL^{2-G_*},
\]
since $\mathcal D^{\frac{1}{2R}}\ll1$.  The difference between this
pairing and the one with $\mathsf K$ has absolute value at most
$\|F_0\|_\infty^2$ times the left hand side of
\eqref{eq:mult-bad}.  It is therefore absorbed in the same bound.

There are $O_K(L)$ dyadic intervals for $D_0$.  Substitution in
\eqref{eq:mult-amplify} gives $|Q_1|\ll XVL^{3-G_*}$.
Take $G_*=D+5$, with $D=2A+30$, and choose $H,K_0$ according to
\eqref{eq:mult-parameters}.  The accuracies in the major arc
calculation may be chosen after these constants are fixed.
Equations \eqref{eq:mult-split} and \eqref{eq:mult-major} prove
\eqref{eq:mult-Q}.  Each dyadic sum in \eqref{eq:mult-typeII} is
therefore bounded, before Perron integration, by
\[
                  \ll (X/V)^{\frac{1}{2}}(XVL^{-D})^{\frac{1}{2}}
                    =XL^{-\frac{D}{2}}.
\]
The $O(L^3)$ intervals and the $O(L)$ cost of the integral give
$\ll xL^{4-\frac{D}{2}}\ll xL^{-A}$.  This proves
\eqref{eq:mult-dual}, and duality gives \eqref{eq:mult-goal}.
\end{proof}

\section*{Use of AI}
ChatGPT (OpenAI) assisted in the development of the proposed
multiplier argument, the literature search and the preparation
of the manuscript.

\end{document}